\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{navy}{HTML}{123D62}
\usepackage[colorlinks,allcolors=navy]{hyperref}
\hypersetup{pdftitle={Estimating a Treatment Effect That Varies Little Across Many Groups},
 pdfauthor={Ryan Saklad}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\cP}{\mathcal P}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\wh}{\widehat}
\newcommand{\Ybar}{\overline Y}
\newcommand{\pbar}{\overline\pi}
\newcommand{\Cheb}{\mathsf T}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.8ex \@plus .6ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}}
\title{Estimating a Treatment Effect That Varies Little\\Across Many Groups}
\author{Ryan Saklad}
\date{}
\begin{document}
\maketitle
\begin{abstract}
An observational study records a group, a treatment and an outcome for each of $n$ people. We want the average effect of the treatment, adjusted for the group. If there are many groups, most of them lack a treated or an untreated person. Pooling the comparisons within the other groups is a standard remedy. If the effect varies, pooling can be biased even when many groups allow a comparison. How much of this bias can be avoided? Let outcomes lie between $0$ and $1$, let the unknown treatment probabilities of the groups lie in $[\eps,1-\eps]$, and let the effect in every group be within $\sigma\le2$ of the average effect. For as many groups as people and a fixed $0<\eps<1/2$, the worst-case mean squared error of pooling is at most of the order $1/n+\sigma^2$. The smallest possible one has the order $1/n+\sigma^2/\log^2(e+n\sigma^2)$. For $\eps=1/4$ this was found by CausalSmith, an automated system for research in causal inference. We determine the order for every number $k$ of groups. Let the group means within each arm differ by at most $b\le1$. With $\alpha=1-2\eps$, $r=\min\{\sigma,\alpha b\}$ and $D=\log(e+kr^2)$, the smallest worst-case mean squared error is
\[
 \min\Bigl\{1,\frac1{n\eps}\Bigr\}+\min\Bigl\{\alpha^2b^2,\frac{k}{n^2\eps}\Bigr\}+r^2\min\Bigl\{1,\frac{k^2}{(n\eps D)^2}\Bigr\}
\]
up to universal constant factors, and one estimator attains this order for all $\sigma$ at once. This shows how the rate that Zeng, Balakrishnan, Han and Kennedy found for a constant effect changes with $\sigma$, a question they left open. For example, let $\eps<1/2$ and $b>0$ be fixed and $2\le k\le n^{0.99}$. The optimal risk has order $1/n$ exactly when $r=O(\sqrt n\log n/k)$. When $\sqrt n\log n/k$ tends to zero, this allows a logarithmic factor more variation than weighting groups by their numbers of records. Pooling tolerates only variation of order $1/\sqrt n$. Our estimators correct the counts of each group by weights made from a Chebyshev polynomial. The lower bound hides the sign of the effect in the group sizes.
\end{abstract}

\section{Introduction}\label{sec:intro}
A registry holds the records of $10{,}000$ patients from $10{,}000$ practices. Each record gives the practice, whether the patient received a treatment, and whether the patient recovered. Practices differ in how often they treat and in how well their patients do. Within a practice, treated and untreated patients are comparable. How accurately can we estimate the average effect of the treatment over all practices?

\paragraph{An example.}
Let the practices have equal size. In half of them a patient is treated with probability $3/4$, and $70\%$ of the treated and $60\%$ of the untreated patients recover. In the other half a patient is treated with probability $1/4$, and the recovery rates are $40\%$ and $30\%$. So the treatment adds $10$ points in every practice. Of all treated patients $62.5\%$ recover, and of all untreated patients $37.5\%$. The difference of these two averages is $25$ points. It is wrong by $15$ points, because most treated patients come from practices in which more patients recover with or without the treatment.

Comparisons within practices avoid this bias, but few practices allow one. If the $10{,}000$ patients fall into the practices at random, about $3{,}679$ practices have no record and about $3{,}679$ have exactly one. Only about $1{,}167$ have both a treated and an untreated patient. \emph{Pooling within groups} takes a weighted average of the differences found in these practices, as does a regression with an indicator for every practice \cite[(9) and footnote~11]{angrist}. In the example, conditional on at least one such practice, the pooled estimate is unbiased. Its standard deviation is about $1.8$ points to first order.

Pooling succeeds here because the effect is the same everywhere. If it varies, pooling estimates a weighted average that need not be the average effect \cite[Theorem~1]{cfhn}. Groups that allow a comparison tend to be the larger ones, and they need not represent the others \cite{miller}. Suppose that half of the patients belong to one hospital, which treats with probability $1/2$ and where the treatment adds $20$ points. The other half belong to $9{,}999$ practices of equal size, which treat with probability $1/4$ and where it adds nothing. The average effect is $10$ points. But the hospital receives about $86\%$ of the weight, and the pooled estimate has an expected value of about $17$ points. This error of $7$ points remains when the numbers of patients and practices grow together. Let $\sigma$ be the largest deviation of the effect in a group from the average effect, here $10$ points. Pooling helps if $\sigma$ is clearly smaller than the bias that it removes, in the first example $15$ points. How much accuracy must be lost when effects vary, and how much of the loss can a better estimator avoid?

\paragraph{The answer in words.}
Take as many groups as records, and let the treatment probabilities range over a fixed interval $[\eps,1-\eps]$ with $0<\eps<1/2$. We judge an estimator by its largest root mean squared error over all populations of this kind whose effects stay within $\sigma$ of their average. Here $\sigma\le2$, which is no restriction for outcomes between $0$ and $1$. The smallest value that an estimator can reach has the order
\begin{equation}\label{eq:words}
 \frac1{\sqrt n}+\frac{\sigma}{\log(e+n\sigma^2)} .
\end{equation}
For pooling the largest error is at most of the order $1/\sqrt n+\sigma$, and in the example with the hospital it stays at about $0.7\,\sigma$. If the treatment probabilities were known, variation would cost nothing, and the error would have the order $1/\sqrt n$ for every number of groups (Remark~\ref{rem:known}). For fixed $\sigma>0$ the smallest worst-case error decays like $1/\log n$, even though most groups allow no comparison. For a constant effect it decays like $1/\sqrt n$. For $\eps=1/4$ the order \eqref{eq:words} was found by the automated system CausalSmith \cite{cslean}. The logarithm is gained by correcting the counts in small groups.

Theorem~\ref{thm:main} gives the order of the smallest error for all numbers $n$ of records and $k$ of groups. It also shows the influence of $\eps$ and of the largest difference $b$ between group means within an arm. The squared error is a sum of three terms. The first is the noise in the rarer arm. The second is the price of finding groups with both treated and untreated records, which is paid even for a constant effect. The third is the price of variation.

\paragraph{What was known.}
Zeng, Balakrishnan, Han and Kennedy \cite{zeng} study this model for binary outcomes and a fixed $\eps$. If the effects are not restricted, the squared error of every estimator is at least of the order $1/n+k^2/(n\log n)^2$ for $k$ up to the order $n\log n$ \cite[Theorem~2, stated for the mean outcome of one arm]{zeng}. For $k$ up to the order $n^2$ a weighted average of the differences within groups has a squared error of at most the order $\sigma^2+1/n+k/n^2$ \cite[Theorem~3]{zeng}. If the effect is constant, the order $1/n+k/n^2$ cannot be improved \cite[Theorem~4]{zeng}. The sharp dependence on $\sigma$ is left open there.

CausalSmith \cite{tan}, an automated system for research in causal inference, has produced working papers and archived runs on the same model. For fixed $\eps$ they give the rate for unrestricted effects \cite[Theorem~1]{cs008} and upper and lower bounds for every $\sigma$ \cite[Theorems~2 and~3]{cs013}. The two bounds have the same order if $\sigma$ is fixed, if $k\ge n\log n$, or if one of $\sigma^2$ and $k^2/(n\log n)^2$ is at most of the order $1/n+k/n^2$. Otherwise they can differ, for $k=n$ by up to $\log^2n$ and for $k$ near $n^{3/4}$ by a factor of the order $\sqrt n$. Archived runs narrow this gap. One gives the rate for $k=n$, $\eps=1/4$ and every $\sigma$, verified in Lean \cite{cslean}. Another gives it if $k$ is at most a small multiple of $n\log n$ and $\sigma^2k^2\ge n^{1+\rho}$ for a fixed $\rho>0$ \cite{csinterior}. A third reports the order $1/n$ for $k\le n$ and $\sigma^2k^2\le n$ \cite{csshrinking}. For binary outcomes the squared error can be kept at $1/n+\alpha^2$ for every $k$ and $\eps$ \cite[Theorem~2]{cs008}. For unrestricted effects, binary outcomes and $\eps\le1/4$, the dependence on $\eps$ is also known in the absence of auxiliary records \cite{cs037}. For treatment probabilities near $1/2$ a rate was proposed with an incomplete proof \cite{csnear}.

\paragraph{What is new.}
Theorem~\ref{thm:main} is one formula for all $n$, $k$, $\eps$, $\sigma$ and $b$, with universal constants. For fixed $\eps$ it settles what these works leave open, essentially the range $n<\sigma^2k^2\le n^{1+o(1)}$, except for $k=n$ and $\eps=1/4$. This range decides how much variation is free. For fixed $0<\eps<1/2$, $b>0$ and $2\le k\le n^{1-\delta}$ with fixed $\delta>0$, the lower bound of \cite{cs013} has the right order. The optimal squared error has order $1/n$ exactly when $r=O(\sqrt n\log n/k)$. Indeed, $x/\log(e+kx^2)$ increases for $x\ge0$, and at $x=\sqrt n\log n/k$ the logarithm has order $\log n$. For sufficiently few groups the condition holds for every $\sigma$. When the threshold tends to zero, corrected counts allow a logarithmic factor more variation than weighting groups by their numbers of records (Section~\ref{sec:limits}). The theorem also shows how the price of variation depends on $\eps$ and $b$. Variation beyond $\alpha b$, the largest possible confounding bias, costs nothing more. One estimator attains the rate for all $\sigma$ at once (Theorem~\ref{thm:adapt}). The proof is complete in this paper and includes explicit error bounds for the two simple estimators of the example.

\paragraph{The idea of the proof.}
The average effect weights a group by its share of the population. Pooling weights it by the information in its records, and this mismatch costs up to $\sigma$. We replace the numbers of treated and untreated records of a group by corrected counts. They vanish if an arm is empty, and their expected values are nearly proportional to the share. A polynomial of degree $h$ reduces the total deviation from proportionality to the order $k/(h\eps)$ records, while the variance grows at most like $e^{2h}$. The best $h$ has the order $D$. Corrected estimators whose bias is proportional to $\sigma$ were used for this model in \cite{csinterior,cslean}. They use a part of the records to divide the groups into large and small ones. Our weights need no such division, and for the second estimator the corresponding term in our bound scales with $\alpha b$. For the lower bound we construct two populations with effects of opposite sign. The law of the group sizes is such that groups seen only a few times look nearly the same in both, and about $D$ records in one small group would be needed to tell them apart. For $k=n$ the sign of the effect is tied to the size of a group in the same way in \cite{cslean}. Chebyshev polynomials and matching moments are standard tools for functionals of distributions with many atoms \cite{jiao,wuyang16,wuyang19}, and \cite{zeng,cs008} use them for treatment effects.

\section{The result}\label{sec:result}
\paragraph{Model.}
A record is a triple $(U,X,Y)$ of a group $U\in\{1,\dots,k\}$, a treatment $X\in\{0,1\}$ and a real outcome $Y$. Group $i$ has the share $p_i=\Pr(U=i)$ and the treatment probability $\pi_i=\Pr(X=1\mid U=i)$. Let $\mu_{xi}$ be the mean of $Y$ given $X=x$ and $U=i$. The effect in group $i$ is $\tau_i=\mu_{1i}-\mu_{0i}$, and the target is
\[
 \tau=\sum_{i=1}^kp_i\tau_i .
\]
If the treatment is independent of the potential outcomes within every group, $\tau$ is the average causal effect. For $0<\eps\le1/2$, $\sigma\ge0$ and $0\le b\le1$ let $\cP=\cP(k,\eps,\sigma,b)$ be the set of laws of a record that satisfy, for all groups $i,j$ of positive share and both arms $x$,
\begin{equation}\label{eq:class}
 \eps\le\pi_i\le1-\eps,\quad\ \abs{\tau_i-\tau}\le\sigma,\quad\ \abs{\mu_{xi}-\mu_{xj}}\le b,\quad\ \abs{\mu_{xi}}\le\tfrac12,\quad\ \Var(Y\mid X=x,U=i)\le1 .
\end{equation}
The first condition is called overlap. The choices $b=1$ and $\sigma=2$ add no restriction to the others. Binary outcomes fit after subtracting $1/2$, and other scales by rescaling. The shares, treatment probabilities and means are unknown. We omit groups of zero share from sums over the population.

An estimator $\wh\tau$ is a function of $n$ independent records and possibly of independent randomness. We study the smallest worst-case error
\[
 R=\inf_{\wh\tau}\ \sup_{P\in\cP}\ \E_P(\wh\tau-\tau)^2 .
\]
Throughout, $\alpha=1-2\eps$ is the length of the interval that contains the treatment probabilities, $r=\min\{\sigma,\alpha b\}$ and $D=\log(e+kr^2)\ge1$.

\begin{thm}\label{thm:main}
There are universal constants $0<c<C$ such that for all integers $n,k\ge1$, all $0<\eps\le1/2$, $\sigma\ge0$ and $0\le b\le1$ the error $R$ lies between $c$ and $C$ times
\begin{equation}\label{eq:rate}
 \min\Bigl\{1,\frac1{n\eps}\Bigr\}+\min\Bigl\{\alpha^2b^2,\frac{k}{n^2\eps}\Bigr\}+r^2\min\Bigl\{1,\frac{k^2}{(n\eps D)^2}\Bigr\} .
\end{equation}
An estimator without randomness attains the upper bound. The lower bound holds even if the outcomes take only the values $\pm1/2$.
\end{thm}

\paragraph{The three terms.}
In the worst case the rarer arm has about $n\eps$ records, and an average over them has a squared error of the order $1/(n\eps)$. This is the first term. To see the scale of the second term, consider $k\ge n\ge2$ groups of equal size, all with treatment probability $\eps$. The expected number of groups with records in both arms is of order $n^2\eps/k$. When the treatment probabilities can differ across groups, the lower bound uses two random populations with different constant effects that give the same distribution for a single record of a group. The population difference between arm means differs from $\tau$ by at most $\alpha b$, with equality possible for $k\ge2$. This caps the second term. The third term is the price of variation. The two simple estimators keep it at $r^2$, pooling if $\sigma\le\alpha b$ and the difference of the arm averages if $\sigma>\alpha b$. If $k$ is small compared with $n\eps D$, the corrected estimators of Section~\ref{sec:counts} reduce it. Table~\ref{tab:rules} lists an estimator that attains the rate in each case. Section~\ref{sec:adapt} combines them into one that does not depend on $\sigma$.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Case & Estimator & Bound for its squared error\\
\midrule
$n\eps\le1$ & report $0$ & $1$\\
$\alpha^2b^2\le k/(n^2\eps)$ & difference of the arm averages & $\alpha^2b^2+6/(n\eps)$\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Otherwise, and $k>n\eps D/1536$:}}\\
\quad$\sigma\le\alpha b$ & pooling within groups & $\sigma^2+40/(n\eps)+80k/(n^2\eps)$\\
\quad$\sigma>\alpha b$ & difference of the arm averages & $\alpha^2b^2+6/(n\eps)$\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Otherwise, and $k\le n\eps D/1536$:}}\\
\quad$\sigma\le\alpha b$ & pooling with corrected counts & Proposition~\ref{prop:corrected}\\
\quad$\sigma>\alpha b$ & arm averages with corrected counts & Proposition~\ref{prop:corrected}\\
\bottomrule
\end{tabular}
\caption{Estimators that attain the rate of Theorem~\ref{thm:main}. Read from the top and use the first case that applies.}\label{tab:rules}
\end{table}

\begin{cor}[fixed overlap]\label{cor:fixed}
Fix $0<\eps<1/2$ and let $b=1$. For all $n,k\ge1$ and $0\le\sigma\le2$ the error $R$ is, up to factors that depend only on $\eps$,
\[
 \frac1n+\min\Bigl\{1,\frac k{n^2}\Bigr\}+\sigma^2\min\Bigl\{1,\frac{k^2}{n^2\log^2(e+k\sigma^2)}\Bigr\} .
\]
For $k=n$ this is $1/n+\sigma^2/\log^2(e+n\sigma^2)$.
\end{cor}

For $k=n$ and $\eps=1/4$ this is the formula of \cite{cslean}. As an instance, also worked out there, let $\sigma=(\log n)/\sqrt n$, slightly more than the noise $1/\sqrt n$ of all records together. Then the root mean squared error has the order $\log n/(\sqrt n\log\log n)$.

\begin{cor}[variation beyond the bias]\label{cor:near}
Let $\sigma\ge\alpha b$. For all $n,k\ge1$, $0<\eps\le1/2$ and $0\le b\le1$ the error $R$ is, up to universal factors,
\[
 \min\Bigl\{1,\frac1{n\eps}\Bigr\}+\alpha^2b^2\min\Bigl\{1,\frac{k^2}{(n\eps)^2\log^2(e+n\eps\alpha^2b^2)}\Bigr\} .
\]
\end{cor}

For $1/4\le\eps\le1/2$ and $b=1$ this is $1/n+\alpha^2\min\{1,k^2/(n^2\log^2(e+n\alpha^2))\}$ up to universal factors. There $\alpha$ measures how far the treatment probabilities may be from one half. This case was proposed for binary outcomes in \cite{csnear}. For $\eps\le1/4$ and $b=1$ the corollary gives the rate of \cite{cs037} without auxiliary records. Theorem~1(a) of \cite{sakladcensus} gives a rate of the same form for the mean of one arm and for the difference of two means, without a bound on the variation of the effect.

\paragraph{An example between two proposed rates.}
Let $k=n$ and $\sigma=(\log n)^2/\sqrt n$. The lower and the upper bound of \cite{cs013} have the orders $(\log n)^2/n$ and $(\log n)^4/n$ here. A question in that paper asks for a construction that attains the upper bound, or for an estimator that improves on it, with the lower bound as the target \cite[Remark~1]{cs013}. By Corollary~\ref{cor:fixed} the squared error has the order $(\log n)^4/(n(\log\log n)^2)$. So the upper bound can be improved, but the lower bound cannot be reached. For $\eps=1/4$ this follows from \cite{cslean}, where the same is shown for $\sigma=(\log n)/\sqrt n$.

\begin{rem}[known treatment probabilities]\label{rem:known}
If the $\pi_i$ were known, the average of $XY/\pi_U-(1-X)Y/(1-\pi_U)$ over the records would be unbiased for $\tau$ with a variance of at most $\frac54\cdot\frac1{n\eps(1-\eps)}\le\frac5{2n\eps}$ for every number of groups. The last two terms in \eqref{eq:rate} are the price of not knowing the treatment probabilities.
\end{rem}

\begin{rem}[the effect and the two means]\label{rem:means}
Let $k=n$, $b=1$ and fix $0<\eps<1/2$. A constant effect can be estimated with a squared error of the order $1/n$. For the mean outcome $t_1=\sum_ip_i\mu_{1i}$ under treatment the squared error is at least of the order $1/\log^2 n$ when the effect may vary freely ($\sigma=2$) \cite[Theorem~2]{zeng}. So it may seem that the difference of two means is much easier to estimate than either mean. But these statements concern two classes, one with a bound on the variation and one without. With $\pbar=\sum_ip_i\pi_i$ we have
\[
 t_1=\E Y+\sum_ip_i(1-\pi_i)\tau_i,\qquad \Bigl|t_1-\E Y-(1-\pbar)\tau\Bigr|=\Bigl|\sum_ip_i(\pi_i-\pbar)(\tau_i-\tau)\Bigr|\le\frac{\alpha\sigma}2 .
\]
So an estimate of the effect gives estimates of both means, with a further error of at most $\alpha\sigma/2$ and noise of the order $1/\sqrt n$. More is true. For all parameters the smallest worst-case squared error over $\cP$ has the same order \eqref{eq:rate} for each of the two means as for the effect. We prove this at the end of Section~\ref{sec:counts}.
\end{rem}

\section{Two simple estimators}\label{sec:simple}
We write $\E[Z;A]$ for the expectation of $Z$ on the event $A$, with the value $0$ in place of $Z$ outside $A$. Let $\Ybar_1$ and $\Ybar_0$ be the average outcomes of all treated and of all untreated records.

\begin{prop}[difference of the arm averages]\label{prop:arms}
Let $\wh\tau=\Ybar_1-\Ybar_0$, and $\wh\tau=0$ if an arm is empty. For every law in $\cP$ we have $\E(\wh\tau-\tau)^2\le\alpha^2b^2+6/(n\eps)$.
\end{prop}

\begin{proof}
Condition on the treatments of all records. The outcomes in the treated arm are then independent with the mean $m_1=\sum_ip_i\pi_i\mu_{1i}/\pbar$, where $\pbar=\sum_ip_i\pi_i$, and a variance of at most $1+\frac14$. The same holds for the untreated arm with a mean $m_0$. The numbers $n_1,n_0$ of records in the arms are binomial, and $\E[1/n_1;n_1\ge1]\le\E[2/(n_1+1)]\le2/(n\pbar)$. So the squared noise is at most $\frac54\cdot\frac2n\bigl(\frac1\pbar+\frac1{1-\pbar}\bigr)\le5/(n\eps)$ on average.

To bound the bias when both arms are present, let $a_x$ be the midpoint of the range of the $\mu_{xi}$. Since $\sum_ip_i(\pi_i-\pbar)=0$,
\[
 m_1-m_0-\tau=\sum_ip_i(\pi_i-\pbar)\Bigl(\frac{\mu_{1i}-a_1}\pbar+\frac{\mu_{0i}-a_0}{1-\pbar}\Bigr),\quad\text{so that}\quad
 \abs{m_1-m_0-\tau}\le\frac b{2\pbar(1-\pbar)}\sum_ip_i\abs{\pi_i-\pbar} .
\]
Let $\alpha>0$, since otherwise the bias is $0$. On $[\eps,1-\eps]$ the convex function $\abs{x-\pbar}$ lies below its chord. Hence
\[
 \sum_ip_i\abs{\pi_i-\pbar}\le\frac2\alpha(\pbar-\eps)(1-\eps-\pbar)=\frac2\alpha\bigl(\pbar(1-\pbar)-\eps(1-\eps)\bigr),
\]
and since $\pbar(1-\pbar)\le\frac14$, the bias is at most $\frac b\alpha\bigl(1-4\eps(1-\eps)\bigr)=\alpha b$. In the example of Section~\ref{sec:intro}, where $\eps=\frac14$ and $b=0.3$, it is equal to $\alpha b$. Finally, an arm is empty with probability at most $e^{-n\pbar}+e^{-n(1-\pbar)}\le\frac1{en}\bigl(\frac1\pbar+\frac1{1-\pbar}\bigr)\le1/(n\eps)$, and then the squared error is $\tau^2\le1$.
\end{proof}

If $b(1+\alpha)\le1$, then $R\sim\alpha^2b^2$ whenever $k/n^2\to\infty$ and $n\eps\alpha^2b^2\to\infty$. Let all shares be $1/k$, let $\omega=\pm1$, and let the groups have independent fair signs $s_i$ with
\[
 \pi_i=\frac{1+\alpha s_i}2,\qquad \mu_{1i}=\frac{\omega b}2(s_i-\alpha),\qquad \mu_{0i}=\frac{\omega b}2(s_i+\alpha)
\]
and outcomes $\pm\frac12$. The effect is $-\omega\alpha b$ in every group. Averaged over $s_i$, a single record of a group has the same law for both values of $\omega$. With probability at least $1-\frac{n(n-1)}{2k}$ no group is seen twice. Then the data say nothing about $\omega$, and hence
\[
 \alpha^2b^2\Bigl(1-\frac{n(n-1)}{2k}\Bigr)\le R\le\alpha^2b^2+\frac6{n\eps} .
\]

Let $S_i$ and $T_i$ be the numbers of treated and untreated records of group $i$. If both are positive, let $\wh\tau_i$ be the difference of the two average outcomes in the group. Put $G_i=S_iT_i/(S_i+T_i)$, with $G_i=0$ for a group without records, and $G=\sum_iG_i$. In weighted sums we omit terms of weight zero.

\begin{prop}[pooling within groups]\label{prop:pooled}
Let $\wh\tau=\sum_iG_i\wh\tau_i/G$, and $\wh\tau=0$ if $G=0$. For every law in $\cP$ we have $\E(\wh\tau-\tau)^2\le\sigma^2+40/(n\eps)+80k/(n^2\eps)$.
\end{prop}

These are the weights of the Mantel--Haenszel risk difference \cite{greenlandrobins}. If the effect varies, it estimates a weighted average of the group effects, both for a few large and for many small groups \cite[Theorem~1]{qiu}. When $G>0$, the estimator is also the coefficient of the treatment in the least squares regression of the outcome on the treatment and indicators of the groups.

\begin{proof}
For $n=1$ the estimate is zero and the claim follows from $\abs{\tau}\le1$. Assume $n\ge2$, so $\E G>0$ by overlap. Condition on the groups and treatments of all records, and let $G>0$. The estimator has the mean $\sum_iG_i\tau_i/G$, which is within $\sigma$ of $\tau$. Its variance is at most $\sum_iG_i^2(1/S_i+1/T_i)/G^2=1/G$. A positive $G$ is at least $1/2$, and for $G=0$ the squared error is at most $1$. Hence
\begin{equation}\label{eq:split}
 \E(\wh\tau-\tau)^2\le\sigma^2+\frac2{\E G}+2\,\Pr\bigl(G\le\tfrac12\E G\bigr)\le\sigma^2+\frac2{\E G}+\frac{8\Var G}{(\E G)^2} .
\end{equation}

We show $\Var G\le\E G$. By the Efron--Stein inequality \cite{efronstein}, $\Var G$ is at most the expected sum of the squared changes of $G$ when one record is removed. Consider a group with $S,T\ge1$ and $N=S+T$. Removing a treated record changes $ST/N$ by $T^2/(N(N-1))$, and removing an untreated one by $S^2/(N(N-1))$. The squares add up to
\[
 \frac{ST^4+TS^4}{N^2(N-1)^2}=\frac{ST}N\cdot\frac{N^2-3ST}{(N-1)^2}\le\frac{ST}N ,
\]
because $ST\ge N-1$ and $N\ge2$. If an arm of the group is empty, nothing changes. This proves the claim.

It remains to bound $\E G$ from below. Let $N_i=S_i+T_i$, which is binomial with the parameters $n$ and $p_i$. Then $\E G_i=\pi_i(1-\pi_i)\,\E(N_i-1)^+$. For $n\ge2$ Jensen's inequality gives
\[
 \E(N_i-1)^+=\E\Bigl[\frac{N_i(N_i-1)}{N_i};N_i\ge1\Bigr]=n(n-1)p_i^2\,\E\frac1{2+N'}\ge\frac{n(n-1)p_i^2}{2+(n-2)p_i},
\]
where $N'$ is binomial with the parameters $n-2$ and $p_i$. The right side is convex in $p_i$. Its sum over the groups is therefore smallest for equal shares, and
\[
 \E G\ge\frac{\eps(1-\eps)\,n(n-1)}{n+2k-2} .
\]
By \eqref{eq:split} the error is at most $\sigma^2+10/\E G\le\sigma^2+40(n+2k)/(n^2\eps)$.
\end{proof}

\section{Correcting the counts}\label{sec:counts}
Pooling multiplies the difference $\wh\tau_i$ by a weight whose mean is not proportional to the share $p_i$. We now construct better weights. In this section the numbers of records are Poisson, so that the counts in different groups and arms are independent.

If the number $S$ of records is Poisson with mean $\lambda$, the group is seen with probability $1-e^{-\lambda}$, which is far from $1$ for small $\lambda$. The following weights repair this as far as possible, up to a constant factor. For $h>1$ a group seen once counts more than once, and this makes up for groups that are not seen.

\begin{lem}[count weights]\label{lem:weights}
For integers $h\ge1$ and $s\ge0$ let
\[
 w_s=1-(-1)^s\,\frac{2\,s!\,h^s}{(2s+2)!}\prod_{j=1}^s\Bigl(1-\frac{j^2}{h^2}\Bigr) .
\]
Then $w_0=0$, $w_s=1$ for $s\ge h$, and $\abs{w_s-1}\le e^{h/4}$ for all $s$. If $S$ is Poisson with mean $\lambda>0$, then
\[
 \abs{1-\E w_S}\le\min\Bigl\{1,\frac4{h\lambda}\Bigr\} .
\]
\end{lem}

For $h=1$ this is the indicator of $S\ge1$. For $h=3$ the weights are $0,\ 1.22,\ 0.98,\ 1,\ 1,\dots$ (rounded).

\begin{proof}
Let $\Cheb_h$ be the Chebyshev polynomial with $\Cheb_h(\cos\theta)=\cos h\theta$, and let
\[
 \Phi(x)=\frac{1-\Cheb_h(1-2x)}{2h^2x},\qquad\text{so that}\qquad \Phi(\sin^2\varphi)=\frac{\sin^2h\varphi}{h^2\sin^2\varphi} .
\]
This is Fej\'er's kernel \cite{fejer}. It is a polynomial of degree $h-1$ with $\Phi(0)=1$ and $0\le\Phi(x)\le\min\{1,1/(h^2x)\}$ on $[0,1]$. Let $\Phi(\lambda/(4h))=\sum_sq_s\lambda^s$. From
\[
 \Cheb_h(1-2x)=\sum_{j=0}^h(-1)^j\frac{4^j}{(2j)!}\,h\,\frac{(h+j-1)!}{(h-j)!}\,x^j\qquad\text{and}\qquad \frac{(h+s)!}{(h-s-1)!}=h\prod_{j=1}^s(h^2-j^2)
\]
we read off $s!\,q_s=1-w_s$. Hence $1-\E w_S=e^{-\lambda}\sum_sq_s\lambda^s=e^{-\lambda}\,\Phi(\lambda/(4h))$.

For $\lambda\le4h$ we have $0\le\Phi(\lambda/(4h))\le\min\{1,4/(h\lambda)\}$. For $\lambda>4h$ let $y=\lambda/(4h)>1$. Then $\abs{\Cheb_h(1-2y)}\le\frac12((4y)^h+1)$, so that $\abs{\Phi(y)}\le(4y)^h/(h^2y)$. Since $\log4y\le4y$, we have $(4y)^h\le e^{4hy}=e^\lambda$. Hence $e^{-\lambda}\abs{\Phi(y)}\le1/(h^2y)=4/(h\lambda)<1$.

It remains to bound the weights. We have $(2s+2)!=2^{s+1}(s+1)!\cdot1\cdot3\cdots(2s+1)\ge2\cdot4^s\,s!\,(s+1)!$, and therefore $\abs{w_s-1}\le(h/4)^s/(s+1)!\le e^{h/4}$.
\end{proof}

The order $1/(h\lambda)$ is the best possible for weights with $w_0=0$ and $w_s=1$ for $s\ge h$. Suppose that $\abs{1-\E w_S}\le\delta/\lambda$ for all $\lambda>0$. We have $1-\E w_S=e^{-\lambda}p(\lambda)$ with a polynomial $p$ of degree at most $h-1$ and $p(0)=1$. The polynomial $\lambda\,p(\lambda)(1-\lambda/h)^h$ has a degree of at most $2h$ and the derivative $1$ at $0$, and on $[0,h]$ its absolute value is at most $\delta$, because $(1-\lambda/h)^h\le e^{-\lambda}$. Markov's inequality for polynomials gives $1\le8h\delta$.

The polynomial $\Phi$ appears in \cite[Definition~13]{cs008} as the relative error of an approximation of $1/x$, and in the corrected estimators of \cite{csinterior,cslean}. Weights on counts were used before by Wu and Yang \cite{wuyang19} for the number of species and by Ma, Zhu, Jiao and Wainwright \cite[arXiv version, (31)]{ma} for a mean over many actions with known target weights.

\begin{lem}[corrected counts]\label{lem:counts}
Let $S$ and $T$ be independent Poisson variables with the means $\lambda\pi$ and $\lambda(1-\pi)$, where $\lambda\ge0$ and $\eps\le\pi\le1-\eps$. Put
\[
 S'=S\,w_{S-1}\,w_T,\qquad T'=T\,w_{T-1}\,w_S,\qquad F=\abs{S'-S}+\abs{T'-T},
\]
where $S'=0$ if $S=0$ and $T'=0$ if $T=0$. Then $S'=T'=0$ if $S=0$ or $T=0$. Moreover:
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] $\E S'=\lambda\pi Q$ and $\E T'=\lambda(1-\pi)Q$ with $Q=\E w_S\,\E w_T$, and $\lambda\abs{1-Q}\le12/(h\eps)$;
\item[(b)] $\E F^2\le180\,e^{2h}/\eps^2$;
\item[(c)] $\E[(S+T)^2/S;\,S\ge1]\le4\lambda/\eps$, and the same holds with $T$ in the denominator.
\end{enumerate}
\end{lem}

\begin{proof}
The first claim follows from $w_0=0$. If $\lambda=0$, both counts vanish and all three parts follow directly. Suppose $\lambda>0$.

(a) For a Poisson variable, $\E[S\,w_{S-1}]=\lambda\pi\,\E w_S$. This gives the two means. Let $u=\abs{1-\E w_S}$ and $v=\abs{1-\E w_T}$. By Lemma~\ref{lem:weights} we have $u\le1$, $\lambda u\le4/(h\eps)$ and $\lambda v\le4/(h\eps)$. Hence $\lambda\abs{1-Q}\le\lambda(u+v+uv)\le12/(h\eps)$.

(b) If $S,T>h$, then $F=0$. For $S\ge1$ we have $\abs{w_{S-1}w_T-1}\le2e^{h/4}+e^{h/2}\le3e^{h/2}$, and likewise for $T\ge1$ with the roles exchanged. Thus $F\le3e^{h/2}(S+T)$. For $m=1,2$ we have
\[
 (\lambda\pi)^m\,\Pr(S\le h)=\sum_{s\le h}(s+1)\cdots(s+m)\,\Pr(S=s+m)\le(h+1)\cdots(h+m) .
\]
Since $\E T^2\le\lambda^2+\lambda$ and $\pi\ge\eps$, it follows that
\[
 \E[(S+T)^2;S\le h]\le2h^2+2(\lambda^2+\lambda)\Pr(S\le h)\le2h^2+\frac{2(h+1)(h+2)}{\eps^2}+\frac{2(h+1)}\eps\le\frac{5(h+2)^2}{2\eps^2} .
\]
The same holds with $T\le h$. So $\E F^2\le9e^h\cdot5(h+2)^2/\eps^2$, and $(h+2)^2\le4e^h$.

(c) We have $(S+T)^2/S=S+2T+T^2/S$, and $\E T^2=\lambda(1-\pi)+\lambda^2(1-\pi)^2$. Moreover $\E[1/S;S\ge1]\le\min\{1,2/(\lambda\pi)\}$. We use the bound $1$ for the first part of $\E T^2$ and $2/(\lambda\pi)$ for the second. The expectation in question is then at most $\lambda\pi+3\lambda(1-\pi)+2\lambda/\pi\le3\lambda+2\lambda/\eps\le4\lambda/\eps$.
\end{proof}

Now let the groups have independent Poisson counts, $S_i$ with mean $Np_i\pi_i$ and $T_i$ with mean $Np_i(1-\pi_i)$, where $N=n/2$. Let $\Ybar_{1i}$ and $\Ybar_{0i}$ be the average outcomes in group $i$, and define $S_i',T_i'$ as in Lemma~\ref{lem:counts}. \emph{Pooling with corrected counts} is the first of the following estimators, and the \emph{arm averages with corrected counts} give the second:
\[
 \frac{\sum_iA_i\wh\tau_i}{\sum_iA_i},\qquad\qquad \frac{\sum_iB_i\Ybar_{1i}}{\sum_iB_i}-\frac{\sum_iC_i\Ybar_{0i}}{\sum_iC_i},
\]
where $A_i=S_i'+T_i'$, $B_i=2S_i+T_i'-S_i'$ and $C_i=2T_i+S_i'-T_i'$. Each estimator is replaced by $0$ if one of its sums of weights is less than $N/2$. By Lemma~\ref{lem:counts} a weight vanishes whenever the average next to it is undefined. In a group with many records in both arms the three weights are $S_i+T_i$, the number of its records. Their means are
\begin{equation}\label{eq:means}
 \E A_i=Np_iQ_i,\quad\ \E B_i=Np_i\bigl(1+(2\pi_i-1)(1-Q_i)\bigr),\quad\ \E C_i=Np_i\bigl(1-(2\pi_i-1)(1-Q_i)\bigr).
\end{equation}
For $p_i>0$ the relative deviations from $Np_i$ are at most $\abs{1-Q_i}$ for $A_i$ and at most $\alpha\abs{1-Q_i}$ for $B_i$ and $C_i$. In the first case they are multiplied by effects within $\sigma$ of their mean, and in the second by outcome means within $b$ of theirs. This gives the factors $\sigma$ and $\alpha b$ in the bounds on the expected centered numerators below.

\begin{prop}[estimators with corrected counts]\label{prop:corrected}
Let $k\le nh\eps/96$, and let the counts be Poisson as above. For every law in $\cP$ the mean squared error of each of the two estimators is at most
\[
 2\cdot10^5\Bigl(\frac{\rho^2k^2}{(nh\eps)^2}+\frac1{n\eps}+\frac{k\,e^{2h}}{(n\eps)^2}\Bigr),
\]
where $\rho=\sigma$ for pooling and $\rho=\alpha b$ for the arm averages.
\end{prop}

\begin{proof}
Consider one ratio $\sum_iW_iZ_i/\sum_iW_i$, where $W_i$ is $A_i$, $B_i$ or $C_i$ and $Z_i$ is $\wh\tau_i$, $\Ybar_{1i}$ or $\Ybar_{0i}$. Let $z_i$ be $\tau_i$, $\mu_{1i}$ or $\mu_{0i}$, respectively. Given the counts, whenever $Z_i$ is defined it has mean $z_i$ and variance at most $v_i=1/S_i+1/T_i$, $1/S_i$ or $1/T_i$, respectively. Otherwise $W_i=0$ and we set $v_i=0$. Let $z=\sum_ip_iz_i$ and $\lambda_i=Np_i$. Since $\sum_i\lambda_i(z_i-z)=0$, equation \eqref{eq:means} and Lemma~\ref{lem:counts}(a) give
\[
 \Bigl|\E\sum_iW_i(Z_i-z)\Bigr|=\Bigl|\sum_i(\E W_i-\lambda_i)(z_i-z)\Bigr|\le\rho\sum_i\lambda_i\abs{1-Q_i}\le\frac{12\rho k}{h\eps} .
\]
Next, $W_i$ differs from $S_i+T_i$ by at most $F_i=\abs{S_i'-S_i}+\abs{T_i'-T_i}$. Lemma~\ref{lem:counts}(b) gives $\Var W_i\le2\Var(S_i+T_i)+2\E F_i^2\le2\lambda_i+360e^{2h}/\eps^2$. With part (c) and $v_i\le2$ we get $\E[W_i^2v_i]\le16\lambda_i/\eps+720e^{2h}/\eps^2$. The groups are independent and $\abs{z_i-z}\le2$. Hence
\[
 \Var\Bigl(\sum_iW_i(Z_i-z)\Bigr)\le\sum_i\bigl(\E[W_i^2v_i]+4\Var W_i\bigr)\le\frac{20N}\eps+\frac{2160\,k\,e^{2h}}{\eps^2} .
\]
If $\sum_iW_i\ge N/2$, the error of the ratio is at most $\frac2N\abs{\sum_iW_i(Z_i-z)}$. The contribution of this event to the mean squared error is therefore at most
\begin{equation}\label{eq:ratio}
 \frac4{N^2}\Bigl(\frac{144\rho^2k^2}{(h\eps)^2}+\frac{20N}\eps+\frac{2160\,k\,e^{2h}}{\eps^2}\Bigr) .
\end{equation}
Finally $\E\sum_iW_i\ge N-12k/(h\eps)\ge\frac34N$ by assumption. By Chebyshev's inequality $\sum_iW_i<N/2$ has a probability of at most $\frac{16}{N^2}\bigl(2N+360\,k\,e^{2h}/\eps^2\bigr)$, and then the squared error is $\tau^2\le1$. For the difference of two ratios we take four times \eqref{eq:ratio} and twice this probability. Inserting $N=n/2$ gives the claim.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
We go through Table~\ref{tab:rules}. In the first case the squared error is $\tau^2\le1$. The bounds of Propositions~\ref{prop:arms} and~\ref{prop:pooled} settle the next three cases, since the third term of \eqref{eq:rate} is at least $r^2/1536^2$ if $k>n\eps D/1536$.

Now let $n\eps>1$, $\alpha^2b^2>k/(n^2\eps)$ and $k\le n\eps D/1536$. We use Proposition~\ref{prop:corrected} with $\rho=r$ and $h=\max\{1,\lfloor D/8\rfloor\}$. Then $h\ge D/16$, and so $k\le nh\eps/96$. The first term in the proposition is at most $256\,r^2k^2/(n\eps D)^2$, and this is $256$ times the third term of \eqref{eq:rate}. For the last term let $\kappa=k/(n\eps)$ and $y=kr^2$, so that $D=\log(e+y)$ and $e^{2h}\le e^2(e+y)^{1/4}$. If $y\le e$, then $D\le2$, and
\[
 \frac{k\,e^{2h}}{(n\eps)^2}=\frac{\kappa\,e^{2h}}{n\eps}\le\frac{2}{1536}\cdot e^2(2e)^{1/4}\cdot\frac1{n\eps}\le\frac1{n\eps} .
\]
If $y>e$, we compare with $r^2k^2/(n\eps D)^2=y\kappa/(n\eps D^2)$. The quotient of the two is
\[
 \frac{e^{2h}D^2}y\le\frac{e^2(2y)^{1/4}\log^2(2y)}y\le\frac{128}9 .
\]
The maximum of the middle expression is at $\log(2y)=8/3$.

It remains to pass from Poisson counts to $n$ records. Extend the sample to an infinite sequence of independent records with the same law. Let $M$ be an independent Poisson variable with mean $n/2$. The estimator based on the first $M$ records has the independent Poisson counts used above. With only $n$ records we use this estimate if $M\le n$ and report $0$ otherwise. Since $\tau^2\le1$, this increases the mean squared error by at most $\Pr(M>n)\le(e/4)^{n/2}\le2/n\le1/(n\eps)$. Taking the conditional expectation given the $n$ records removes the randomness of $M$ and does not increase the mean squared error.
\end{proof}

\begin{proof}[Proof of the statement on the means in Remark~\ref{rem:means}]
Exchanging the arms preserves $\cP$ and interchanges $t_1$ and $t_0=\sum_i p_i\mu_{0i}$. Subtracting estimates of these means costs at most twice the sum of their squared errors. Hence either minimax risk is at least $R/4$. This argument also works within the two-outcome class.

For the upper bound, replacing untreated outcomes by zero makes the effect $t_1$ in a law in $\cP(k,\eps,1,b)$. Apply Theorem~\ref{thm:main}. Only the third term of \eqref{eq:rate} can change. It stays the same if $\sigma\ge\alpha b$, and is bounded by $\alpha^2 b^2$, which the first two terms cover if $n\eps\le1$ or $\alpha^2b^2\le k/(n^2\eps)$.

Otherwise form $m=\lfloor n/3\rfloor\ge n/5$ disjoint triples of the original records. For $s=0,1$ keep the first record in each triple if the first two treatments are $s,1-s$, and the third otherwise. Each sample consists of independent records with density
\[
  1-a_s(1-a_s)+(1-a_s)\mathbf 1_{\{X=s\}},\qquad a_s=\Pr(X=s),
\]
relative to the original law. This density lies in $[3/4,2]$, so both arms have conditional probability at least $\eps/3$ in each group. Conditional outcome laws are unchanged, and the group effects are within $2\sigma$ of either new average $\tau^{(s)}$. The densities differ by $X-\pbar$, so
\[
 \tau^{(1)}-\tau^{(0)}=\sum_i p_i(\pi_i-\pbar)\tau_i
 =\E Y+(1-\pbar)\tau-t_1 .
\]
Estimate all three effects by Theorem~\ref{thm:main}. With $(m,\eps/3,2\sigma)$ in place of $(n,\eps,\sigma)$, the terms of \eqref{eq:rate} grow by factors at most $15,75,900$, respectively, since the original second term is $k/(n^2\eps)$, $\sigma\le r_{\rm new}\le2\sigma$ and $D_{\rm new}\ge D$.

Use $\Ybar+(1-\overline X)\wh\tau-\wh\tau^{(1)}+\wh\tau^{(0)}$, with bars denoting averages over all $n$ records. Its absolute error is bounded by the three absolute estimation errors plus the absolute deviation of the sample average of $Y+(1-X)\tau$ from its expectation. The latter has mean square at most $9/(2n)$ since $\E Y^2\le5/4$ and $\abs\tau\le1$. Squaring the sum costs a factor of four, regardless of dependence.
\end{proof}

\section{One estimator for all \texorpdfstring{$\sigma$}{sigma}}\label{sec:adapt}
The choice in Table~\ref{tab:rules} uses an upper bound $\sigma$ on the deviation of each group effect from the average. We can dispense with this information.

\begin{thm}[unknown variation]\label{thm:adapt}
There is a universal constant $C$ such that for all integers $n,k\ge1$, all $0<\eps\le1/2$ and $0\le b\le1$ there is a deterministic estimator that does not use $\sigma$ and whose mean squared error is at most $C$ times \eqref{eq:rate} for every $\sigma\ge0$ and every law in $\cP(k,\eps,\sigma,b)$.
\end{thm}

We start with pooling and move the estimate into a succession of intervals, one for each degree of correction. This is a form of Lepski's method \cite{lepski,goldenshluger}. The bias bound falls like $1/h$, while the noise bound grows exponentially in $h$. We can therefore afford to reduce the degree by a constant factor and make the intervals wider than the noise would suggest. This separation of scales also occurs in deconvolution with dominating bias \cite{butucea}. To control how far the intervals miss their target we use three independent estimates at each degree.

\begin{lem}[median of three]\label{lem:fourth}
Write $e_B(x)=(\abs{x-\tau}-B)_+$. Let $Z$ be the median of three independent copies $Z_i$ of a report with $\E e_B(Z_i)^2\le V$. Then
\[
 \E e_B(Z)^2\le\tfrac32 V,\qquad
 \E e_B(Z)^4\le 3V^2,\qquad
 \E e_{B+s}(Z)^2\le\frac{3V^2}{16s^2}\quad(s>0).
\]
\end{lem}
\begin{proof}
At least two reports are as far from $\tau$ as the median. Thus $2e_B(Z)^2\le\sum_i e_B(Z_i)^2$ and $e_B(Z)^4\le\sum_{i<j}e_B(Z_i)^2e_B(Z_j)^2$. Take expectations and use $4s(x-s)_+\le x^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:adapt}]
Let $\theta=\alpha b$. Use the first two rows of Table~\ref{tab:rules} whenever they apply. Otherwise $n\eps>1$, so $n\ge3$. Divide the first $3m$ records into three blocks of size $m=\lfloor n/3\rfloor$. Put
\[
 u=\frac1{m\eps},\quad v=\frac{k}{m^2\eps},\quad \kappa=ku,\quad
 D_\rho=\log(e+k\rho^2),\quad q_\rho=\frac{\kappa}{D_\rho},\quad
 \Phi_m(\rho)=u+v+\rho^2\min\{1,q_\rho^2\}.
\]
Since $n\le5m$ and the first two minima in \eqref{eq:rate} are attained by their second entries, $\Phi_m(r)$ is at most $25$ times \eqref{eq:rate}. We use $C$ for universal constants.

\emph{The degrees.} For integers $h\ge4$ put
\[
 \beta_h=8192\kappa/h,\qquad y_h=\kappa e^{19h},\qquad s_h=\sqrt{u y_h^3}.
\]
For $0\le\rho\le1$ let
\[
 h(\rho)=\max\left\{4,\left\lceil\max\left\{\frac{D_\rho}{114},\frac{-\log\kappa}{19}\right\}\right\rceil\right\}.
\]
Use all degrees $4\le h\le h(1)$ with $4\beta_h\le1$ and $y_h\ge1$. Denote this set by $\mathcal H$. It may be empty.

For $q_\rho\ge10^{-7}$ we have $\rho^2\le10^{14}\Phi_m(\rho)$. Otherwise $h=h(\rho)$ belongs to $\mathcal H$, since $\beta_h\le 8192\cdot114 q_\rho$ and $19h\ge-\log\kappa$. Moreover
\begin{equation}\label{eq:degree-adapt}
 (8\rho\beta_h+s_h)^2\le (10^{16}+2e^{228})\Phi_m(\rho).
\end{equation}
Indeed, writing $D=D_\rho$ and $q=q_\rho$, the ceiling gives $y_h^3\le e^{228}\max\{1,\kappa^3 e^{D/2}\}$. Since $e^{D/2}\ge (D/2)^4/4!$, we have $D^4\le384e^{D/2}$. Thus
\[
 \kappa^3 e^{D/2}=\frac qD q^2 D^4 e^{D/2}
 \le \frac qD(e+k\rho^2)\le1+\frac{\rho^2q^2}{u},
\]
where $384q^2\le1$. This proves \eqref{eq:degree-adapt}.

\emph{The reports.} Let $Z_0$ and $\widetilde Z_0$ be the medians over the blocks of pooling and the difference of the arm averages. Propositions~\ref{prop:pooled} and~\ref{prop:arms} and their proofs give
\[
 \E(Z_0-\tau)^2\le\tfrac32(\sigma^2+40u+80v),\qquad
 \E e_{4\theta}(\widetilde Z_0)^2\le9u.
\]
For the second bound, condition on the treatment indicators alone. When both arms occur the conditional mean differs from $\tau$ by at most $\theta$. When an arm is empty the squared error is at most one.

For each $h\in\mathcal H$ form the two corrected estimates of Section~\ref{sec:counts} on each block. Take an independent Poisson variable $M$ of mean $N=m/2$, use the first $M$ records if $M\le m$ and report zero otherwise. Average each estimate over $M$ with the records fixed. Let $Z_h,\widetilde Z_h$ be the medians of these block estimates, in the same order as above. We claim that
\begin{equation}\label{eq:alarms}
 \E e_{2\sigma\beta_h+s_h}(Z_h)^2+
 \E e_{8\theta\beta_h+s_h}(\widetilde Z_h)^2\le C u/y_h .
\end{equation}

To see this, write $U=\sum_i W_i(Z_i-z)$ for the numerator of the error of one ratio, in the notation of Proposition~\ref{prop:corrected}. The condition $4\beta_h\le1$ ensures $k\le mh\eps/96$. On the event that the required denominators are at least $N/2$, each ratio has error at most
\[
 \frac2N\abs{\E U}+\frac2N\abs{U-\E U}
 \le 48\rho\kappa/h+\frac2N\abs{U-\E U},
\]
where $\rho=\sigma$ for pooling and $\rho=\theta$ for either arm. The first terms fit within $2\sigma\beta_h$ for pooling and, together, within $8\theta\beta_h$ for the two arms. The variance and small-denominator bounds in that proof therefore bound the expected squared excess beyond these allowances by $C u(1+\kappa e^{2h})$. As in the proof of Theorem~\ref{thm:main}, reporting zero on $M>m$ costs at most $\Pr(M>m)\le2/m\le u$. Averaging over $M$ cannot increase the squared excess, by convexity of $e_B^2$. Lemma~\ref{lem:fourth} gives \eqref{eq:alarms}, since $u^2(1+y_h)^2/s_h^2\le4u/y_h$. The sum of $1/y_h$ over $\mathcal H$ is at most two by geometric decay. All degrees may use the same blocks.

\emph{The intervals.} Begin at $Z_0$. For each $h\in\mathcal H$ in increasing order, move the current estimate to the nearest point of $[Z_h-s_h,Z_h+s_h]$. Finally do the same for one interval with center $Z_*$ and radius $R_*$ given by
\[
 (Z_*,R_*)=
 \begin{cases}
 (\widetilde Z_0,4\theta),&q_\theta\ge10^{-7},\\
 (\widetilde Z_h,8\theta\beta_h+s_h),&q_\theta<10^{-7},\quad h=h(\theta).
 \end{cases}
\]
This last interval satisfies $R_*^2\le C\Phi_m(\theta)$ and $\E e_{R_*}(Z_*)^2\le Cu$. None of the choices uses $\sigma$.

Write $R_0=0$, $R_h=s_h$ and call the final answer $T$. At any index $j$ in this order and for any $B\ge0$,
\[
 \E(T-\tau)^2\le 2(2R_j+B)^2+2\sum_{i\ge j}\E e_{R_i+B}(Z_i)^2 .
\]
Indeed, let $a=B+\max_{i\ge j}e_{R_i+B}(Z_i)$. Every interval from $j$ onwards meets $[\tau-a,\tau+a]$. After step $j$ the estimate is within $2R_j+a$ of $\tau$, and each later projection preserves this bound. Square and take expectations.

If $\sigma\ge\theta$, use $j=*$ and $B=0$. Otherwise, if $q_\sigma\ge10^{-7}$, use $j=0$ and $B=\sigma$, which covers every $2\sigma\beta_h$. In the remaining case use $j=h(\sigma)$ and $B=2\sigma\beta_j$, which covers the allowances at all later degrees. In each case \eqref{eq:alarms} and the bounds for the two endpoints and \eqref{eq:degree-adapt} give $\E(T-\tau)^2\le C\Phi_m(r)$.
\end{proof}

For $k\le n$ and fixed $\eps<1/2$ we may dispense with $b$ as well. Keep the first row of Table~\ref{tab:rules}, skip the second and omit the last interval. The effects in two groups differ by at most $2b$, so take $\sigma'=\min\{\sigma,2b\}$ and $\rho=\min\{\sigma',1\}$. The two comparisons with pooling apply at $q_\rho$ and $h(\rho)$, with at most twice the bias allowances since $\sigma'\le2\rho$. Hence the error is at most $C\Phi_m(\rho)$. Since $v\le5u$, $r\le\rho\le2r/\alpha$ and $D_\rho\ge D_r$, this is at most $C/\alpha^2$ times \eqref{eq:rate}.

\section{The lower bound}\label{sec:lower}
\paragraph{Two worlds.}
All outcomes in this section are $\pm1/2$, so that $\Pr(Y=\frac12\mid X=x,U=i)=\frac12+\mu_{xi}$. Let $\omega=\pm1$, and for each sign let the law in $\cP$ be drawn at random. For $\Delta>0$, suppose that $\omega\tau\ge\Delta$ with probability at least $1-\eta$ for both signs, or that this holds for $-\omega\tau$. Suppose also that the two resulting laws of the data have a total variation distance of at most $\delta$. A test based on the sign of $\wh\tau$, with ties broken arbitrarily, has error probabilities summing to at least $1-\delta$. So for one of the signs $\Pr(\abs{\wh\tau-\tau}\ge\Delta)\ge\frac{1-\delta}2-\eta$, and
\begin{equation}\label{eq:worlds}
 R\ge\Delta^2\Bigl(\frac{1-\delta}2-\eta\Bigr) .
\end{equation}
For the distance we use the squared Hellinger distance $H^2=\int(\sqrt f-\sqrt g)^2$ of two densities $f$ and $g$. The total variation distance is at most $H$. For laws with independent components $H^2$ is at most the sum of the squared distances of the components. If $f=c+d$ and $g=c-d$, then, taking both quotients to be zero where $c=0$,
\begin{equation}\label{eq:hellinger}
 H^2=\int\frac{4d^2}{(\sqrt{c+d}+\sqrt{c-d})^2}\le\int\frac{2d^2}c .
\end{equation}

\paragraph{The first term: noise.}
Let one group have share $1$, treatment probability $\eps$ and means $\mu_0=0$ and $\mu_1=\omega\Delta$ with $\Delta^2=\min\{\frac1{16},\frac1{18n\eps}\}$. The Kullback--Leibler divergence of the outcomes of one treated record in the two worlds is $4\Delta\operatorname{artanh}(2\Delta)\le9\Delta^2$, so that the divergence of all data is at most $9n\eps\Delta^2\le\frac12$. By Pinsker's inequality $\delta\le\frac12$, and \eqref{eq:worlds} gives $R\ge\Delta^2/4\ge\frac1{72}\min\{1,1/(n\eps)\}$.

\paragraph{A hidden sign.}
The second term, and the third for $\eps\ge\frac14$, rest on groups that look the same in both worlds if they are seen once. For a constant effect and fixed $\eps$ this idea is used in the proof of \cite[Theorem~4]{zeng}.

\begin{lem}[hidden sign]\label{lem:sign}
Let $f_0$ be a law on a finite set, and let $\E_0$ be the expectation for independent observations with this law. Let $a_0,a_1$ be functions with $\E_0a_0=\E_0a_1=\E_0a_0a_1=0$ and $\abs{a_0}+\abs{a_1}\le3/4$. For $\omega=\pm1$ let $m$ observations be independent with the density $1+s(a_0+\omega a_1)$ relative to $f_0$, where $s=\pm1$ is a fair sign common to all $m$ observations. Averaged over $s$, their joint density relative to $f_0^{\otimes m}$ is $c+\omega d$ with functions $c>0$ and $d$ that do not depend on $\omega$. We have $d=0$ for $m\le1$, and
\[
 \E_0\frac{d^2}c\le4.6^m\,\E_0a_0^2\,\E_0a_1^2\qquad(m\ge2).
\]
\end{lem}

\begin{proof}
Write $z_1,\dots,z_m$ for the observations. Averaging the product of the densities over $s$ leaves the subsets $J$ of $\{1,\dots,m\}$ with an even number of elements,
\[
 c+\omega d=\sum_{\abs J\text{ even}}\ \prod_{j\in J}\bigl(a_0(z_j)+\omega a_1(z_j)\bigr),\qquad
 d=\sum_{\abs J\text{ even}}\ \sum_{\substack{I\subset J\\\abs I\text{ odd}}}\ \prod_{j\in I}a_1(z_j)\prod_{j\in J\setminus I}a_0(z_j) .
\]
The products in $d$ are orthogonal under $f_0^{\otimes m}$. In each of them both $\abs I$ and $\abs{J\setminus I}$ are odd, hence at least $1$. There are at most $3^m$ of them, and $\E_0a_0^2,\E_0a_1^2\le1$. So $\E_0d^2\le3^m\,\E_0a_0^2\,\E_0a_1^2$, and there is no such product if $m\le1$. Finally $c$ is the average over both signs $s$ and $\omega$ of the product of the densities. By the inequality between arithmetic and geometric means
\[
 c\ge\prod_{j=1}^m\Bigl(\bigl(1-(a_0+a_1)^2\bigr)\bigl(1-(a_0-a_1)^2\bigr)\Bigr)^{1/4}(z_j)\ge\Bigl(\frac7{16}\Bigr)^{m/2},
\]
and $3\sqrt{16/7}<4.6$.
\end{proof}

\paragraph{The second term: groups with both arms.}
If $k\le n$, the second term of \eqref{eq:rate} is at most the first. So let $k>n$, and let $\alpha b>0$. All shares are $1/k$. Let $\pbar=\min\{2\eps,\frac12\}$, $\gamma_1=\min\{\alpha,\frac12\}$ and $\gamma_0=\pbar\gamma_1/(1-\pbar)\le\gamma_1$. The groups have independent fair signs $s_i$, and with a number $0<g\le b/8$ we put
\[
 \pi_i=\pbar(1+\gamma_1s_i),\qquad \mu_{1i}=\omega g(s_i-\gamma_1),\qquad \mu_{0i}=\omega g(s_i+\gamma_0) .
\]
Then $1-\pi_i=(1-\pbar)(1-\gamma_0s_i)$. For $\eps\le\frac14$ the values of $\pi_i$ are $\eps$ and $3\eps$, and for $\eps\ge\frac14$ they are $\eps$ and $1-\eps$. The effect is $-\omega g(\gamma_1+\gamma_0)$ in every group. So all conditions in \eqref{eq:class} hold, even with $\sigma=0$.

Let $f_0$ be the law of $(X,Y)$ in which $X=1$ with probability $\pbar$ and $Y$ is an independent fair choice from $\pm\frac12$. Since $(1+\gamma_1s)(s-\gamma_1)=s(1-\gamma_1^2)$ and $(1-\gamma_0s)(s+\gamma_0)=s(1-\gamma_0^2)$, a record from a group with the sign $s$ has the density $1+s(a_0+\omega a_1)$ relative to $f_0$, where
\[
 a_0=\gamma_1,\quad a_1=4gY(1-\gamma_1^2)\quad\text{if }X=1,\qquad\qquad a_0=-\gamma_0,\quad a_1=4gY(1-\gamma_0^2)\quad\text{if }X=0 .
\]
Here $\E_0a_0^2=\pbar\gamma_1^2/(1-\pbar)\le4\eps\alpha^2$ and $\E_0a_1^2\le4g^2$, and Lemma~\ref{lem:sign} applies. The group labels have the same law in both worlds. We condition on them. Then the groups are independent, and by \eqref{eq:hellinger} a group with $m\ge2$ records contributes at most $2\cdot4.6^m\cdot16\eps\alpha^2g^2$ to the squared Hellinger distance. Groups with fewer records contribute nothing. The number $m$ is binomial with the parameters $n$ and $1/k$, and $n<k$, so that
\[
 \E[4.6^m;m\ge2]\le\sum_{m\ge2}\frac{(4.6\,n/k)^m}{m!}\le\frac{n^2}{k^2}\,(e^{4.6}-5.6)\le\frac{94\,n^2}{k^2} .
\]
The $k$ groups together contribute at most $3008\,\eps\alpha^2g^2n^2/k$ on average. We choose $\alpha^2g^2=\min\{\alpha^2b^2/64,\ k/(12032\,n^2\eps)\}$. Then this is at most $\frac14$, and $\delta\le\frac12$. Since $\abs\tau\ge g\gamma_1\ge\alpha g/2$, \eqref{eq:worlds} with $\Delta=\alpha g/2$ and $\eta=0$ gives $R\ge\alpha^2g^2/16$. This has the order of the second term.

\paragraph{The third term: hidden group sizes.}
Now the sign of the effect is tied to the size of a group, and the sizes are chosen such that small counts reveal little about it. For $k=n$ and treatment probabilities in $[\frac14,\frac12]$ a construction of this kind is in \cite{cslean}.

\begin{lem}[hidden moments]\label{lem:moments}
Let $l\ge1$ be an integer, $\nu>0$ and $\beta=256l^2\nu$. There is a pair of random variables $V\in[\nu,\beta]$ and $\zeta\in\{-1,1\}$ with $\E[V^q\zeta]=0$ for $q=1,\dots,l+1$ and
\[
 \E\zeta\ge\tfrac45,\qquad \E V\le\tfrac{11}5\nu,\qquad \E V^2\le\tfrac65\nu\beta .
\]
\end{lem}

\begin{proof}
Let $v_0,\dots,v_l$ be the points of $[16\nu,\beta]$ at which the Chebyshev polynomial of degree $l$ for this interval takes the values $\pm1$. Let $L_i$ be the value at $\nu$ of the Lagrange basis polynomial for $v_i$, so that $f(\nu)=\sum_iL_if(v_i)$ for all polynomials $f$ of degree at most $l$. Since $\nu$ lies outside the interval, the $L_i$ alternate in sign, and
\[
 \sum_i\abs{L_i}=\Cheb_l\Bigl(1+\frac{30\nu}{\beta-16\nu}\Bigr)\le \Cheb_l\Bigl(1+\frac1{8l^2}\Bigr)\le\cosh\tfrac12<\tfrac87 .
\]
Here we used $\beta-16\nu\ge240l^2\nu$ and $\Cheb_l(1+x)=\cosh(l\operatorname{arcosh}(1+x))\le\cosh(l\sqrt{2x})$. Give the point $V=\nu$ with $\zeta=1$ the mass $1$, and the point $V=v_i$ with $\zeta=-\sgn L_i$ the mass $\abs{L_i}\nu/v_i$. For $1\le q\le l+1$ the integral of $V^q\zeta$ is $\nu^q-\nu\sum_iL_iv_i^{q-1}=0$. The points other than $\nu$ have a total mass of at most $\frac87\cdot\frac1{16}=\frac1{14}$. After division by the total mass, $\E\zeta\ge(1-\frac1{14})/(1+\frac1{14})>\frac45$. Moreover $\E V\le\nu(1+\frac87)$ and $\E V^2\le\nu^2+\frac87\nu\beta$.
\end{proof}

We prove the third lower bound for $k\ge k_0$ with a large universal constant $k_0$. For $k<k_0$ the third term is at most $\min\{1,k_0^2/(n\eps)^2\}\le k_0^2\min\{1,1/(n\eps)\}$ and thus covered by the first. We may assume $r>0$, so that $\eps<\frac12$. Let $K=k-1$ and $l=\lceil D\rceil$. One ordinary group has weight $1$, treatment probability $\frac12$ and both means $0$. The other $K$ groups are small. They are independent, with random weights whose law is given below. The share of a group is its weight divided by the sum $\Sigma\ge1$ of all weights. Conditional on the latent variables, draw an infinite sequence of independent records and truncate it independently at $M\sim\mathrm{Pois}(4n\Sigma)$. The group counts are independent Poisson variables with means $4n$ times their weights. The order of the group samples can be restored by a uniformly random interleaving in either world. Since $\Pr(M<n)\le 8^{n-1}\E[8^{-M}]\le 8^{n-1}e^{-7n/2}<0.04$, a test on the first $n$ records, with an arbitrary answer if $M<n$, has error at most its fixed-size error plus $0.04$ in either world. We therefore add $0.04$ to $\eta$ in \eqref{eq:worlds}.

\emph{Construction for $\eps\ge\frac14$.} Take $(V,\zeta)$ from Lemma~\ref{lem:moments} with
\[
 \nu=\min\Bigl\{\frac1{43008\,nl},\frac1K\Bigr\},\qquad\text{so that}\qquad\Theta=4n\beta\le\frac l{42} .
\]
Given $(V,\zeta)$, let the weight $V'$ of the group be $V$ with probability $\nu/V$ and $0$ otherwise. Then $\E[V'^q\zeta]=\nu\,\E[V^{q-1}\zeta]$. This is at least $\frac45\nu$ for $q=1$ and vanishes for $2\le q\le l+2$. Let $s$ be a fair sign, independent of $(V',\zeta)$, let $g=r/(16\alpha)\le b/16$, and put
\[
 \pi=\frac{1+\alpha s}2,\qquad \mu_1=\frac{\omega\zeta gs}{1+\alpha s},\qquad \mu_0=\frac{\omega\zeta gs}{1-\alpha s} .
\]
The means are at most $2g\le b/8$ in absolute value. The effect is $-2\alpha g\,\omega\zeta/(1-\alpha^2)$. It is at most $r/6$ in absolute value, so that all effects are within $\sigma$ of their average. The average effect contains the first moment of $V'\zeta$. The data show only the higher ones, because a single record does not reveal $\omega\zeta$.

In detail, let $f_0$ be the law in which $X$ and $Y$ are independent fair choices, and let $\xi=1$ for treated and $\xi=-1$ for untreated records. A record of the group has the density $1+s(\alpha\xi+\omega\zeta\cdot4gY)$. By Lemma~\ref{lem:sign} with $\omega\zeta$ in the place of $\omega$, $m$ records have the density $c+\omega\zeta d$. The number $m$ is Poisson with mean $\theta=4nV'$. We average over $(V',\zeta)$ and apply \eqref{eq:hellinger}. Since $\abs{\E[e^{-\theta}\theta^m\zeta]}\le\E[e^{-\theta}\theta^m]$, one group contributes at most
\begin{equation}\label{eq:sumA}
 2\cdot\alpha^2\cdot4g^2\sum_{m\ge2}\frac{4.6^m}{m!}\,\Bigl|\E\bigl[e^{-\theta}\theta^m\zeta\bigr]\Bigr|\le8\alpha^2g^2\sum_{q\ge l+3}\frac{5.6^q}{q!}\,\E\theta^q
\end{equation}
to the squared distance. For the inequality we expanded $e^{-\theta}$ and used that the moments $\E[\theta^q\zeta]$ vanish for $2\le q\le l+2$. The factor $5.6^q$ collects the terms $\binom qm4.6^m$. Now $\E V'^2=\nu\E V\le\frac{11}5\nu^2\le\frac1{200}\beta^2$, so that $\E\theta^q\le\Theta^q/200$ for $q\ge2$. With $q!\ge(q/e)^q$ and $q>l\ge42\Theta$,
\[
 \frac{(5.6\,\Theta)^q}{q!}\le\Bigl(\frac{5.6\,e}{42}\Bigr)^q\le e^{-q} .
\]
The contribution \eqref{eq:sumA} is thus at most $\frac{r^2}{32}\cdot\frac1{200}\cdot\frac{e^{-l-3}}{1-e^{-1}}\le10^{-4}r^2e^{-l}$. By the choice of $l$ we have $Kr^2e^{-l}\le kr^2/(e+kr^2)\le1$. All groups together contribute at most $10^{-4}$, and $\delta\le0.01$.

It remains to bound $\tau$. We have $-\omega\tau=\frac{2\alpha g}{1-\alpha^2}\,\Sigma^{-1}\sum\zeta V'$, where the sum is over the $K$ small groups. It has a mean of at least $\frac45K\nu$ and a variance of at most $K\E V'^2\le\frac{11}5K\nu^2$. By Chebyshev's inequality it is at least $\frac25K\nu$ except with probability $14/K$. Also $\E\sum V'=K\nu\le1$, and $\Sigma\le1+2K\nu\le3$ except with probability $3/K$. Hence $-\omega\tau\ge\Delta=rK\nu/60$ except with probability $17/K$. For large $K$ the bound \eqref{eq:worlds} gives $R\ge\Delta^2/4$. Since $l\le2D$ and $K\ge k/2$,
\[
 \Delta=\frac r{60}\min\Bigl\{\frac K{43008\,nl},1\Bigr\}
\]
is at least a universal constant times $r\min\{1,k/(n\eps D)\}$.

\emph{Construction for $\eps<\frac14$.} Now $\alpha\ge\frac12$, and no hidden sign $s$ is needed. Let
\[
 \nu=\min\Bigl\{\frac1{43008\,nl},\frac{2\eps}K\Bigr\},\qquad u=\frac\nu{2\eps}\ge2\nu,
\]
and take $(V,\zeta)$ from Lemma~\ref{lem:moments}. The group has the weight $V$ in the treated arm and $V+u$ in the untreated arm. Its treatment probability $V/(2V+u)$ is less than $\frac12$ and at least $\nu/(2\nu+u)=2\eps/(1+4\eps)\ge\eps$. Let $\mu_1=\frac r{16}\omega\zeta$ and $\mu_0=0$. All conditions in \eqref{eq:class} hold as before. The average effect contains $\E[\zeta(2V+u)]=u\,\E\zeta$, while the treated records show only moments $\E[V^q\zeta]$ with $q\ge1$.

In detail, only treated outcomes distinguish the two worlds. With $m$ treated records their density relative to fair choices is $\prod_j(1+\frac r4\omega\zeta Y_j)=c+\omega\zeta d$ with $\frac r4\abs{Y_j}=\frac r8\le\frac18$. As in Lemma~\ref{lem:sign}, $\E_0d^2\le2^m(r/8)^2$ and $c\ge(1-\frac1{64})^{m/2}$, so that $\E_0[d^2/c]\le2.1^m\,r^2/64$, and $d=0$ for $m=0$. The numbers $m$ and $t$ of treated and untreated records are Poisson with the means $\theta=4nV$ and $\theta+4nu$. In the sum over $t$ we expand $(\theta+4nu)^t$ in powers of $\theta$. The powers of $4nu$ then add up to the factor $e^{4nu}$, which cancels. Hence one group contributes at most
\[
 \frac{2r^2}{64}\sum_{m\ge1,\,t\ge0}2.1^m\Bigl|\E\Bigl[\zeta\,e^{-2\theta-4nu}\frac{\theta^m(\theta+4nu)^t}{m!\,t!}\Bigr]\Bigr|\le\frac{r^2}{32}\sum_{q\ge l+2}\frac{(2.1+2+1)^q}{q!}\,\E\theta^q ,
\]
because $\E[\theta^q\zeta]=0$ for $1\le q\le l+1$. Again $4n\beta\le l/42$, and $\E V^2\le\frac65\nu\beta\le\frac1{200}\beta^2$. As before the contribution of a group is at most $\frac{r^2}{32}\cdot\frac1{200}\cdot\frac{e^{-l-2}}{1-e^{-1}}\le10^{-4}r^2e^{-l}$, and $\delta\le0.01$.

Here $\omega\tau=\frac r{16}\,\Sigma^{-1}\sum\zeta(2V+u)$. The sum has a mean of at least $\frac45Ku$. Its variance is at most $K\E(2V+u)^2\le K(8\E V^2+2u^2)\le620\,l^2Ku^2$, where we used $\nu\le u/2$. So the sum is at least $\frac25Ku$ except with probability $3900\,l^2/K$. The total weight satisfies $\E\Sigma\le1+K(\frac{22}5\nu+u)\le1+\frac{16}5Ku$ with $Ku\le1$, and so $\Sigma\le1+\frac{21}5=5.2$ except with probability $620\,l^2/K$. Hence $\omega\tau\ge\Delta=rKu/208$ except with probability $5000\,l^2/K$. This probability is small for $k\ge k_0$, because $l\le1+\log(e+k)$. Since
\[
 Ku=\min\Bigl\{\frac K{86016\,nl\eps},1\Bigr\},
\]
the bound $R\ge\Delta^2/4$ again has the order of the third term. The largest of the three lower bounds is at least a third of their sum. This proves Theorem~\ref{thm:main}.\qed

\section{Proofs of the corollaries}\label{sec:cor}
\begin{proof}[Proof of Corollary~\ref{cor:fixed}]
Since $\sigma\le2$, we have $\frac\alpha2\sigma\le r\le\sigma$. Hence $D\le\log(e+k\sigma^2)\le D+\log(4/\alpha^2)\le(1+\log(4/\alpha^2))D$. The remaining factors in \eqref{eq:rate} that contain $\eps$ and $\alpha$ are constants. For $k=n$ the second term is $1/n$, and the minimum in the third is attained by the fraction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:near}]
Here $r=\alpha b$. If $n\eps\le1$, both expressions lie between $1$ and $3$. Let $n\eps>1$. Put $\kappa=k/(n\eps)$ and $y=n\eps\alpha^2b^2$, so that $D=\log(e+\kappa y)$, and let $L=\log(e+y)$. Then $n\eps$ times \eqref{eq:rate} is $1+\min\{y,\eps\kappa\}+y\min\{1,(\kappa/D)^2\}$, and $\min\{y,\eps\kappa\}\le\min\{y,\kappa\}$. We compare this with $1+y\min\{1,(\kappa/L)^2\}$.

The term $\min\{y,\kappa\}$ is harmless. This is clear if $\kappa\le1$, if $y\le e$ or if $\kappa\ge L$. If $1<\kappa<L$ and $y>e$, then $y\kappa^2/L^2\ge\frac12\kappa^2\ge\frac12\kappa$, because $L^2\le2y$ for $y\ge e$.

It remains to exchange $D$ and $L$. Let $\kappa\ge1$. Then $L\le D\le L+\log\kappa$. If $\log\kappa\le L$, then $D\le2L$. If $\log\kappa>L$, then $\kappa/D\ge\kappa/(2\log\kappa)\ge1$, and both minima are $1$. Now let $\kappa<1$. Then $D\le L$. If $y\kappa^2\ge1$, then $D\ge\log(e+\sqrt y)\ge\frac12L$. If $y\kappa^2<1$, the terms with $D$ and with $L$ are both at most $1$.
\end{proof}

\section{What the theorem does not say}\label{sec:limits}
\paragraph{What a bound on $\sigma$ is needed for.}
The estimator of Theorem~\ref{thm:adapt} uses $\eps$ and $b$ but not $\sigma$. Its thresholds serve only to establish the rate. The size of its error still depends on $\sigma$, and a statement about it needs a bound on $\sigma$. The data often cannot supply this bound. To detect that the effects in $k$ equally large groups have a standard deviation $\Delta$, at least of the order $\sqrt k/\Delta^2$ records are needed, even if the treatment probabilities are close to one half \cite[Theorem~2]{sakladtesting}. With as many records as groups this requires a $\Delta$ of at least the order $n^{-1/4}$. By \eqref{eq:words}, however, variation matters for the accuracy as soon as $\sigma$ is large compared with $n^{-1/2}$. In between, a small $\sigma$ has to be justified by knowledge of the subject. In \cite{sakladtesting} variation is to be detected and the common effect is a nuisance. Here a bound on the variation is assumed and the average effect is the target.

\paragraph{The gain over simple estimators.}
How large is the logarithmic gain when $k=n$? For illustration, give $k-1$ equal groups a combined share $x$, leaving share $1-x$ for one group. Set their respective effects to $0.1(1-x)/a$ and $-0.1x/a$, where $a=\max\{x,1-x\}$, so $\tau=0$ and $\sigma=0.1$. Let each type have treatment probability $1/4$ or $1/2$, and let the conditional outcome variance be $1/4$.

We approximate the error of the pooled and corrected ratios with all $n$ records. Use independent Poisson counts in the small groups, the large group's mean counts with no correction, and replace the denominator by its mean without a cutoff. On the grid $x=1/200,\ldots,199/200$ together with $x=1-1/k$, the largest approximate root mean squared errors of pooling over the shares and treatment probabilities are $7.4$, $7.2$ and $7.2$ percentage points for $n=10^4$, $10^6$ and $10^8$. Minimizing the corresponding maximum for corrected counts over $1\le h\le120$ gives $6.6$, $4.3$ and $3.0$ points at $h=26,46,64$, respectively. At these sizes Table~\ref{tab:rules} still selects ordinary pooling for $b=1$ and $\eps=1/4$.

Let $2\le k=o(n)$ and fix $\eps<1/2$. With two groups of equal size and treatment probabilities $1/2$ and $\eps$, the pooled estimate converges to a value that can be wrong by $\alpha^2\sigma/(2-\alpha^2)$ for $\sigma\le b$. Take group effects $\sigma$ and $-\sigma$ and means $\mu_{1i}=-\mu_{0i}=\tau_i/2$. For $\eps=1/4$ this error is $\sigma/7$.

Consider instead the average of the $\wh\tau_i$ with weights $N_i=S_i+T_i$ over groups with both arms \cite[Theorem~3]{zeng}. Report zero if there are none. For $k\le n\eps/8$ the squared error is at most of order $1/(n\eps)+(\sigma k/(n\eps))^2$. To see this, let $H_i$ count the records discarded from group $i$, and put $H=\sum_iH_i$. Given $N_i=m$, we have $\E[H_i^2\mid N_i=m]\le2m^2 e^{-\eps m}$. Thus $\E H^2\le2k^2/\eps^2$ by Cauchy--Schwarz. Also $\Pr(H\ge n/2)\le3^k e^{-\eps n/2}\le e^{-\eps n/4}$, by conditioning on the groups and choosing for each group either arm as absent or neither. On $H<n/2$ the conditional mean given groups and treatments differs from $\sum_iN_i\tau_i/n$ by at most $2\sigma H/n$, and this last average has variance at most $1/n$. The conditional variance on this event contributes at most
\[
 \frac4{n^2}\sum_i\E[N_i^2(1/S_i+1/T_i); S_i T_i>0]\le\frac{16}{n\eps},
\]
by the binomial bound in Proposition~\ref{prop:arms} given $N_i$. On the exceptional event the conditional squared error is at most $6$.

For fixed $\eps$, $2\le k=o(n)$ and $0<\sigma\le b$, the bias can reach order $\sigma k/n$. Give $k-1$ small groups share $1/n$ each and effect $\sigma$, and the remaining group effect zero, with means as above and all treatment probabilities $1/2$. Except with exponentially small probability the large group has both arms and at least half the records. Then discarding $H$ records lowers the sample average of the effects by at least $\sigma H/(2n)$. The expected number of small groups seen once is $(k-1)(1-1/n)^{n-1}$, and even if the large group fails either condition the change in either direction is at most $\sigma$. Thus the error stays of order $1/n$ up to $\sigma$ of order $\sqrt n/k$ in this range, as reported in \cite{csshrinking}. Corrected counts improve the threshold by a logarithmic factor when $k\le n^{1-\delta}$ for fixed $\delta>0$ and both thresholds are within range.

\paragraph{The logarithm comes from unequal groups.}
In the lower bound for the third term one group has a share bounded away from zero with high probability, and the other groups are small. If no share exceeds a fixed multiple of $1/n$, more is possible. For $k=n$, fixed $\eps$ and outcomes in a bounded interval the mean of each arm can then be estimated with a root mean squared error of the order $(\log\log n/\log n)^2$, without any bound on the variation \cite[Theorem~5]{dewasurendra}. The same bound holds for the effect. It is smaller than the $1/\log n$ of \eqref{eq:words} for a fixed $\sigma>0$, whereas the error of pooling can still be of the order $\sigma$.

\paragraph{Overlap on both sides.}
The overlap assumption ensures that the mean in each arm can in principle be observed. Suppose instead that a group of share $w\in(0,1)$ is always treated, and that we still specify a mean for its unobserved arm. Start with all outcomes zero and change only this unobserved mean to $\min\{\sigma,b,1/2\}$. Both populations satisfy the bounds on means and variation and give identical records. Their effects differ by $w\min\{\sigma,b,1/2\}$.

\paragraph{No confidence intervals.}
We bound the error of an estimate and do not construct intervals. With a known $\sigma$, the conditional bias and variance bounds for $G>0$ in Proposition~\ref{prop:pooled} give a valid interval (use $[-1,1]$ if $G=0$), but we do not determine the shortest possible length. For effects without a bound on their variation a lower bound for this length is in \cite{csinference}.

\paragraph{Other bounds on the variation.}
We bound the largest deviation of a group effect from the average. A bound on the weighted variance $\sum_ip_i(\tau_i-\tau)^2$ is weaker, since it allows large deviations in small groups. For $k=n$ a CausalSmith run \cite{csenergy} reports partial results and a different rate. De~Chaisemartin \cite{chaisemartin} and Kwon and Sun \cite{kwonsun} study how to trade bias against variance when the effects, or their variation, are bounded. The former has known shares and an unbiased estimate of the effect in every group. The latter construct confidence intervals from a regression with given regressors. Here most groups have no estimate of their own, and the loss comes from the unknown sizes of the groups that are rarely seen.

\paragraph{Formal verification.}
The Lean~4 proofs with Mathlib \cite{lean,mathlib} cover Theorem~\ref{thm:main}, both corollaries, the bounds for known treatment probabilities and for the two means in Remarks~\ref{rem:known} and~\ref{rem:means}, Theorem~\ref{thm:adapt} and Lemma~\ref{lem:fourth}. They also give the rates for the logarithmic examples following the corollaries. The formal proofs establish rates up to universal factors. The choices of weights and numerical constants can differ from those used above.

\paragraph{Research and writing disclosure.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed substantially to the literature search, formulation of the results, proofs, examples, Lean formalization, computational checks and drafting of this paper.

\end{document}